\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\title{Universal Algebra in Lean~4: Congruences, Isomorphism Theorems, Free Term Algebras, Equational Logic, and Birkhoff's HSP Theorem}
\author{Contributed by Jaden Wong}
\date{December 27, 2026}

\begin{document}
\sloppy
\maketitle

\begin{abstract}
We present a self-contained, zero-import Lean~4.37.1 formalization (\texttt{UniversalAlgebra.lean}, namespace \texttt{UniversalAlgebra}, 2{,}113 lines, 90{,}685 bytes) of classical finitary universal algebra following Burris and Sankappanavar. Working solely over Lean's core library---with no Mathlib dependencies, no \texttt{sorry}s, no \texttt{admit}s, no \texttt{native\_decide}, and no custom axioms---we machine-check: (i)~finitary algebraic signatures \texttt{Signature}, algebras \texttt{Algebra sig}, binary and indexed direct products, homomorphisms, isomorphisms, and subalgebras with intersections, images, preimages, and inductive generation; (ii)~congruences and kernel congruences, together with a constructive finite-tuple quotient lifter \texttt{liftFin} that avoids \texttt{Classical.choice} in defining quotient algebras $A/\theta$, canonical projections, and the universal property of quotients; (iii)~the First, Second (both saturation and image forms), and Third Isomorphism Theorems for universal algebras; (iv)~the Correspondence Theorem establishing an order-preserving bijection between congruences containing $\ker f$ and congruences of the codomain of any surjective homomorphism~$f$ (plus its specialization to $A/\theta$); (v)~the complete lattice structure on $\mathrm{Congruence}\,A$ with meets given by intersection and joins given by inductively generated congruences; (vi)~free term algebras $\mathrm{Term}\,\Sigma\,X$, substitution, their universal property, and the canonical quotient presentation $A \cong T_{\Sigma}(A)/\ker(\mathrm{eval}_{\mathrm{id}})$; (vii)~Birkhoff's equational deduction system (hypothesis, reflexivity, symmetry, transitivity, congruence, and substitution), its characterization as the least fully invariant congruence, soundness, and completeness via the Lindenbaum--Tarski quotient algebra; (viii)~closure of equational classes under $\mathbf{H}$ (homomorphic images), $\mathbf{S}$ (subalgebras), and $\mathbf{P}$ (direct products), together with Birkhoff's HSP Variety Theorem for classes of nonempty algebras; and (ix)~concrete witness instances for monoids ($(\mathbb{N},+,0)$, the parity homomorphism to $(\mathbb{B},\oplus,\mathrm{false})$, an instantiated First Isomorphism Theorem, and a non-associative counterexample), groups ($(\mathbb{Z},+,0,-)$ with a syntactic Birkhoff derivation of $(x^{-1})^{-1} \approx x$), and lattices ($(\mathbb{B},\land,\lor)$ and $(\mathbb{N},\min,\max)$ with a syntactic derivation of meet-idempotency from absorption). All 30 audited declarations compile under Lean~4.37.1 with exit code~0, zero warnings, zero errors, and only standard Lean axioms (12 using \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}; 3 using \texttt{Classical.choice} and \texttt{Quot.sound}; 9 using \texttt{propext} and \texttt{Quot.sound}; 2 using \texttt{Quot.sound}; 2 using \texttt{propext}; and 2 using no axioms at all).
\end{abstract}

\noindent\textbf{MSC2020:} 08B05, 08A30.\\
\textbf{Keywords:} universal algebra, congruence lattice, isomorphism theorems, free term algebras, Birkhoff equational logic, HSP variety theorem, Lean~4 formalization.

\section{Introduction}
Universal algebra abstracts the structural theorems common to groups, rings, monoids, lattices, and other equational structures into a single theory of algebras over an arbitrary signature $\Sigma$. The pillars of this theory---congruences and their complete lattice structure, the three isomorphism theorems and the correspondence theorem, free term algebras, Birkhoff's equational logic \cite{birkhoff1935}, and the HSP characterization of varieties---form the core of standard references such as Burris and Sankappanavar \cite{burris1981} and Gr\"atzer \cite{gratzer2008}.

This manuscript accompanies a single-file, zero-import Lean~4.37.1 formalization (\texttt{UniversalAlgebra.lean}, namespace \texttt{UniversalAlgebra}) verified directly by the Lean~4.37.1 kernel \cite{moura2021}. Working without Mathlib forces every foundational mechanism to be built transparently: in particular, our constructive tuple-lifting function \texttt{liftFin} constructs quotient algebra operations without invoking \texttt{Classical.choice}, keeping quotient projections, the universal property of quotients, and the free term algebra universal property free of choice. The full verification transcript and \texttt{\#print axioms} audit of 30 key declarations are preserved in \texttt{anc/verification.log}.

\section{Signatures, Algebras, Homomorphisms, and Subalgebras}
\label{sec:basics}

\begin{definition}[Signature and Algebra]
A finitary \emph{signature} (\texttt{Signature : Type (u + 1)}) consists of a type of operation symbols $\mathrm{Op} : \mathrm{Type}\,u$ and an arity assignment $\mathrm{arity} : \mathrm{Op} \to \mathbb{N}$. A \emph{$\Sigma$-algebra} (\texttt{Algebra sig : Type (max u (w + 1))}) consists of a carrier type $A.\mathrm{carrier} : \mathrm{Type}\,w$ and an interpretation
\[
A.\mathrm{eval} : (f : \Sigma.\mathrm{Op}) \to (\mathrm{Fin}\,(\Sigma.\mathrm{arity}\,f) \to A.\mathrm{carrier}) \to A.\mathrm{carrier}.
\]
\end{definition}

Note that Lean reserves the token \texttt{$\Sigma$} for dependent sums, so the formalization names signature parameters \texttt{sig}. Because operations are indexed by \texttt{Fin (sig.arity f)}, arbitrary finite arities (including $0$-ary constants) and infinite operation symbol sets are handled uniformly without list-length side conditions. We also allow possibly empty carriers throughout Sections~\ref{sec:basics}--\ref{sec:eqlogic}, ensuring maximal generality for the isomorphism theorems and equational soundness, and impose nonemptiness only where classically required (Birkhoff's HSP theorem in Section~\ref{sec:hsp}).

We construct the trivial terminal algebra \texttt{unitAlgebra} on \texttt{PUnit}, the binary direct product \texttt{ProdAlg A B}, and the arbitrary indexed direct product \texttt{PiAlg A} over any index type $\iota : \mathrm{Type}\,v$.

\begin{definition}[Homomorphisms and Isomorphisms]
A \emph{homomorphism} $f : A \to B$ (\texttt{Hom A B}) is a function $A.\mathrm{carrier} \to B.\mathrm{carrier}$ satisfying
\[
f(A.\mathrm{eval}\,op\,\bar{a}) = B.\mathrm{eval}\,op\,(f \circ \bar{a})
\]
for all $op \in \Sigma.\mathrm{Op}$ and $\bar{a} : \mathrm{Fin}\,(\Sigma.\mathrm{arity}\,op) \to A.\mathrm{carrier}$. An \emph{isomorphism} (\texttt{Iso A B}) consists of mutually inverse homomorphisms \texttt{toHom} and \texttt{invHom}.
\end{definition}

We prove homomorphism extensionality (\texttt{Hom.ext}), identity and associativity laws, universal pairing (\texttt{Hom.pair}) and indexed product lifting (\texttt{Hom.piLift}) with uniqueness (\texttt{Hom.piLift\_unique}), and closure of isomorphisms under reflexivity, symmetry, and transitivity. Because Lean's core library omits \texttt{Function.Bijective}, we define \texttt{Iso.Bijective} directly and prove \texttt{Iso.ofBijective}, showing that every bijective homomorphism induces an algebra isomorphism.

A \emph{subalgebra} (\texttt{Subalgebra A}) is a predicate $S : A.\mathrm{carrier} \to \mathrm{Prop}$ closed under every operation of~$\Sigma$. Each subalgebra yields an algebra \texttt{S.toAlgebra} on the subtype $\{ x \mid S\,x \}$ with injective inclusion \texttt{S.subtype}. We formalize the whole subalgebra \texttt{top}, binary and arbitrary intersections (\texttt{inf}, \texttt{sInf}), inductive subalgebra generation (\texttt{generate}) with Galois equivalence \texttt{Subalgebra.generate\_le\_iff}, forward images \texttt{map}, preimages \texttt{comap}, and homomorphism ranges \texttt{Hom.range} with surjective corestriction \texttt{Hom.toRange}.

\section{Congruences and Their Complete Lattice Structure}
\label{sec:congr}

\begin{definition}[Congruence]
A \emph{congruence} on $A$ (\texttt{Congruence A}) is an equivalence relation $r : A.\mathrm{carrier} \to A.\mathrm{carrier} \to \mathrm{Prop}$ satisfying operation compatibility: for all $f \in \Sigma.\mathrm{Op}$ and $\bar{a}, \bar{b} : \mathrm{Fin}\,(\Sigma.\mathrm{arity}\,f) \to A.\mathrm{carrier}$,
\[
(\forall i,\; r(a_i, b_i)) \implies r(A.\mathrm{eval}\,f\,\bar{a},\; A.\mathrm{eval}\,f\,\bar{b}).
\]
\end{definition}

We define the refinement partial order $\theta \le \varphi \iff \forall x, y,\; \theta.r(x,y) \to \varphi.r(x,y)$ and prove \texttt{Congruence.ext}, reflexivity, transitivity, and antisymmetry. The bottom congruence \texttt{bot A} is equality, the top congruence \texttt{top A} is the total relation, binary meet \texttt{inf} is pairwise intersection, and arbitrary meet \texttt{sInf} is arbitrary intersection. Every homomorphism $f : A \to B$ induces its \emph{kernel congruence} \texttt{f.ker := Congruence.comap f (Congruence.bot B)}, and \texttt{Hom.injective\_iff\_ker\_eq\_bot} proves that $f$ is injective iff $\ker f = \bot$.

To construct joins without impredicative detour, we define the inductive closure \texttt{Congruence.GenRel A R} under the constructors \texttt{of}, \texttt{refl}, \texttt{symm}, \texttt{trans}, and \texttt{compat}, and set \texttt{generate R := \{ r := GenRel A R, ... \}}.

\begin{theorem}[Complete Lattice of Congruences]
For every algebra $A$:
\begin{enumerate}
\item (\texttt{Congruence.generate\_le\_iff}) For every binary relation $R$ on $A$ and congruence $\theta$ on $A$,
\[
\mathrm{generate}\,R \le \theta \iff \forall x, y,\; R(x, y) \to \theta.r(x, y).
\]
This proof depends on no axioms at all.
\item Setting $\theta \sqcup \varphi := \mathrm{generate}(\theta.r \lor \varphi.r)$ and $\bigsqcup \mathcal{S} := \mathrm{generate}(\exists \theta \in \mathcal{S},\; \theta.r)$, the poset $(\mathrm{Congruence}\,A, \le)$ forms a complete lattice (\texttt{congruence\_completeLattice}), and the generated supremum equals the intersection of all upper bounds (\texttt{Congruence.sSup\_eq\_sInf\_upperBounds}).
\end{enumerate}
\end{theorem}

\section{Quotient Algebras and Constructive Finite-Tuple Lifting}
\label{sec:quot}

Defining an $n$-ary operation on $\mathrm{Quotient}\,\theta.\mathrm{toSetoid}$ ordinarily invokes \texttt{Classical.choice} (via \texttt{Quotient.choice} or \texttt{Classical.choose}) to pick representatives for all $n$ arguments simultaneously. To keep the quotient construction constructive, we define \texttt{liftFin} by structural recursion on $n$:
\begin{itemize}
\item For $n = 0$, \texttt{liftFin 0 f hresp q := f Fin.elim0}.
\item For $n + 1$, \texttt{liftFin (n + 1) f hresp q} applies \texttt{Quotient.lift} to $q(0)$, fixing the head argument $a_0$ and recursing on the remaining $n$ arguments with \texttt{fun rest => f (finCons a0 rest)}.
\end{itemize}
By induction on $n$, \texttt{liftFin\_mk} establishes the exact computation law
\[
\mathrm{liftFin}\,n\,f\,h_{\mathrm{resp}}\,(\lambda i.\; [\![a_i]\!]) = f(\bar{a}),
\]
using only \texttt{[propext, Quot.sound]} and zero choice axioms. Using \texttt{liftFin}, we define:
\begin{itemize}
\item the quotient algebra \texttt{QuotientAlg $\theta$} ($A/\theta$) on \texttt{Quotient $\theta$.toSetoid};
\item the canonical projection \texttt{mkHom $\theta$ : Hom A (QuotientAlg $\theta$)}, proving surjectivity (\texttt{mkHom\_surjective}), exactness (\texttt{mkHom\_eq\_iff}), and $\ker(\pi_\theta) = \theta$ (\texttt{ker\_mkHom}).
\end{itemize}

\begin{theorem}[Universal Property of Quotients (\texttt{existsUnique\_liftHom})]
For any congruence $\theta$ on $A$ and any homomorphism $f : A \to B$ with $\theta \le \ker f$, there exists a unique homomorphism $g : A/\theta \to B$ (explicitly \texttt{liftHom $\theta$ f h}) such that $g \circ \pi_\theta = f$.
\end{theorem}
\begin{proof}
Well-definedness of $g([\![x]\!]) := f(x)$ follows directly from $\theta \le \ker f$. Homomorphism preservation is verified by finite-tuple quotient induction (\texttt{finQuot\_ind}) together with \texttt{liftFin\_mk} and $f$'s \texttt{map\_eval}. Uniqueness follows by \texttt{Quotient.inductionOn}. Notice that this entire proof uses only \texttt{[propext, Quot.sound]}.
\end{proof}

As an immediate corollary, whenever $\theta \le \varphi$, we obtain the surjective canonical quotient map \texttt{quotientMap h : Hom (QuotientAlg $\theta$) (QuotientAlg $\varphi$)}.

\section{Isomorphism Theorems and the Correspondence Theorem}
\label{sec:isos}

\begin{theorem}[First Isomorphism Theorem (\texttt{firstIsoTheorem})]
For every homomorphism $f : A \to B$, there is an algebra isomorphism
\[
A / \ker f \;\cong\; \mathrm{range}(f)
\]
whose forward map factors $f$ as $f = \iota_{\mathrm{range}(f)} \circ \varphi \circ \pi_{\ker f}$ (\texttt{firstIsoTheorem\_factorization}).
\end{theorem}

For a subalgebra $S$ of $A$ and a congruence $\theta$ on $A$, define the \emph{$\theta$-saturation} of $S$ by
\[
S^\theta := \{ a \in A \mid \exists s \in S,\; \theta.r(a, s) \},
\]
proved to be a subalgebra of $A$ containing $S$ (\texttt{Subalgebra.saturate}, \texttt{Subalgebra.le\_saturate}), and let $\theta|_S$ denote the restricted congruence on $S$ (\texttt{Congruence.restrict}). We formalize both standard forms of the Second (Diamond) Isomorphism Theorem:

\begin{theorem}[Second Isomorphism Theorem]
Let $S$ be a subalgebra of $A$ and $\theta$ a congruence on $A$.
\begin{enumerate}
\item \emph{Saturation form (\texttt{secondIsoTheorem}):} $S / (\theta|_S) \;\cong\; S^\theta / (\theta|_{S^\theta})$.
\item \emph{Image form (\texttt{secondIsoTheoremImage}):} $S / (\theta|_S) \;\cong\; \pi_\theta(S)$, where $\pi_\theta(S)$ is the image subalgebra of $S$ in $A/\theta$.
\end{enumerate}
\end{theorem}

For congruences $\theta \le \varphi$ on $A$, define the quotient congruence $\varphi/\theta := \ker(\mathrm{quotientMap}\,h)$ on $A/\theta$ (\texttt{quotCongr}). It satisfies $(\varphi/\theta).r(\pi_\theta x, \pi_\theta y) \iff \varphi.r(x, y)$ (\texttt{quotCongr\_mk}).

\begin{theorem}[Third Isomorphism Theorem (\texttt{thirdIsoTheorem})]
For any congruences $\theta \le \varphi$ on $A$,
\[
(A / \theta) / (\varphi / \theta) \;\cong\; A / \varphi.
\]
\end{theorem}

\begin{theorem}[Correspondence Theorem (\texttt{correspondenceTheorem})]
Let $f : A \to B$ be a surjective homomorphism. The pushforward map \texttt{pushCongr} and pullback map \texttt{Congruence.comap f} form an order-preserving bijection (\texttt{CongruenceOrderIso f}) between
\[
\{ \varphi \in \mathrm{Congruence}\,A \mid \ker f \le \varphi \}
\quad\text{and}\quad
\mathrm{Congruence}\,B.
\]
Moreover, corresponding congruences yield isomorphic quotients: $A/\varphi \cong B / f_*(\varphi)$. Specializing to $f = \pi_\theta$ gives the congruence correspondence for $A/\theta$ (\texttt{quotientCorrespondence}), and \texttt{quotientCorrespondence\_eq\_quotCongr} proves that the image of $\varphi \ge \theta$ coincides identically with $\varphi/\theta$.
\end{theorem}

\section{Free Term Algebras and Equational Logic}
\label{sec:eqlogic}

For any signature $\Sigma$ and variable type $X$, we define terms inductively:
\[
\mathrm{Term}\,\Sigma\,X \;\;::=\;\; \mathrm{var}\,x \;\mid\; \mathrm{app}\,f\,(\bar{t} : \mathrm{Fin}\,(\Sigma.\mathrm{arity}\,f) \to \mathrm{Term}\,\Sigma\,X),
\]
forming the free term algebra \texttt{termAlgebra sig X}. Given any assignment $\mathrm{env} : X \to A.\mathrm{carrier}$, recursive evaluation \texttt{Term.eval env} defines a homomorphism \texttt{Term.evalHom env : Hom (termAlgebra sig X) A}. We prove:
\begin{itemize}
\item \emph{Homomorphism commutation} (\texttt{Term.map\_eval\_term}): $h(\mathrm{eval}_{\mathrm{env}}(t)) = \mathrm{eval}_{h \circ \mathrm{env}}(t)$.
\item \emph{Universal property} (\texttt{Term.term\_universal\_property}): every assignment $\mathrm{env} : X \to A$ extends uniquely to a homomorphism $T_\Sigma(X) \to A$.
\item \emph{Substitution} (\texttt{Term.subst}, \texttt{Term.eval\_subst}, \texttt{Term.subst\_id}, \texttt{Term.subst\_comp}): evaluation commutes with substitution, and substitution forms a monad on term algebras.
\item \emph{Canonical presentation} (\texttt{Term.isoQuotientTerm}): every $\Sigma$-algebra $A$ is isomorphic to a quotient of the free term algebra on its own carrier, $A \cong T_\Sigma(A)/\ker(\mathrm{eval}_{\mathrm{id}})$.
\item \emph{Finite variable support} (\texttt{Term.vars}, \texttt{Term.eval\_congr\_vars}): evaluation depends only on variables occurring in the finite list \texttt{vars t}.
\end{itemize}

An equation over $X$ is a pair $e = (s, t) \in \mathrm{Eqn}\,\Sigma\,X$. An algebra $A$ \emph{satisfies} $e$ (\texttt{Satisfies A e}) if $\mathrm{eval}_{\mathrm{env}}(s) = \mathrm{eval}_{\mathrm{env}}(t)$ for all $\mathrm{env} : X \to A.\mathrm{carrier}$, and \emph{models} a set $E$ (\texttt{Models A E}) if it satisfies every $e \in E$.

\begin{definition}[Birkhoff's Equational Deduction (\texttt{Derives E s t})]
The derivability relation $E \vdash s \approx t$ is the least relation closed under six rules:
\begin{enumerate}
\item \emph{Hypothesis (\texttt{hyp}):} $E(s, t) \implies E \vdash s \approx t$.
\item \emph{Reflexivity (\texttt{refl}):} $E \vdash t \approx t$.
\item \emph{Symmetry (\texttt{symm}):} $E \vdash s \approx t \implies E \vdash t \approx s$.
\item \emph{Transitivity (\texttt{trans}):} $E \vdash s \approx t \land E \vdash t \approx u \implies E \vdash s \approx u$.
\item \emph{Congruence (\texttt{compat}):} $(\forall i,\; E \vdash a_i \approx b_i) \implies E \vdash f(\bar{a}) \approx f(\bar{b})$.
\item \emph{Substitution (\texttt{subst}):} $E \vdash s \approx t \implies E \vdash \sigma(s) \approx \sigma(t)$ for any $\sigma : X \to T_\Sigma(X)$.
\end{enumerate}
\end{definition}

A congruence $\theta$ on $T_\Sigma(X)$ is \emph{fully invariant} (\texttt{IsFullyInvariant $\theta$}) if it is closed under all substitutions $\sigma : X \to T_\Sigma(X)$. We package derivability as \texttt{derivesCongr E} and prove that it is the least fully invariant congruence containing~$E$ (\texttt{derivesCongr\_fullyInvariant}, \texttt{derivesCongr\_le\_of\_fullyInvariant}, with zero axioms).

\begin{theorem}[Soundness and Completeness of Equational Logic]
Let $E : \mathrm{Eqn}\,\Sigma\,X \to \mathrm{Prop}$ and $s, t \in T_\Sigma(X)$.
\begin{enumerate}
\item \emph{Soundness (\texttt{birkhoff\_soundness}):} For every $\Sigma$-algebra $A$, if \texttt{Models A E} and $E \vdash s \approx t$, then \texttt{Satisfies A (s, t)}. (Uses only \texttt{[Quot.sound]}.)
\item \emph{Lindenbaum--Tarski model (\texttt{models\_lindenbaum}):} The quotient algebra $L_E := T_\Sigma(X) / (\vdash_E)$ satisfies \texttt{Models $L_E$ E}.
\item \emph{Completeness (\texttt{birkhoff\_completeness}):} If $s \approx t$ holds in every model of $E$ in universe $\max(u, v)$, then $E \vdash s \approx t$.
\item \emph{Equivalence (\texttt{birkhoff\_sound\_and\_complete}):} $E \vdash s \approx t \iff \mathrm{SemEntails}\,E\,s\,t$.
\end{enumerate}
\end{theorem}

\section{HSP Closure and Birkhoff's Variety Theorem}
\label{sec:hsp}

We prove that satisfaction of any equation $e \in \mathrm{Eqn}\,\Sigma\,X$ is preserved by surjective homomorphisms (\texttt{satisfies\_of\_surjective\_hom}), injective homomorphisms (\texttt{satisfies\_of\_injective\_hom}), isomorphisms (\texttt{satisfies\_of\_iso}), subalgebras (\texttt{satisfies\_subalgebra}), quotients (\texttt{satisfies\_quotient}), binary products (\texttt{satisfies\_prod}), and arbitrary indexed products (\texttt{satisfies\_pi}).

For a class $K : \mathrm{Algebra}.\{u, w\}\,\Sigma \to \mathrm{Prop}$, we define the standard class operators:
\begin{itemize}
\item $\mathbf{H}(K)$ (\texttt{OpH K}): algebras admitting a surjective homomorphism from some $A \in K$;
\item $\mathbf{S}(K)$ (\texttt{OpS K}): algebras isomorphic to a subalgebra of some $A \in K$;
\item $\mathbf{P}(K)$ (\texttt{OpP K}): algebras isomorphic to an indexed product $\prod_{i \in \iota} A_i$ with $\iota : \mathrm{Type}\,w$ and each $A_i \in K$.
\end{itemize}
Writing $\mathrm{ModClass}\,E := \{ A \mid \mathrm{Models}\,A\,E \}$, we obtain \texttt{h\_closed\_modClass}, \texttt{s\_closed\_modClass}, \texttt{p\_closed\_modClass}, the combined closure theorem \texttt{hsp\_closed\_modClass} ($\mathbf{H}\mathbf{S}\mathbf{P}(\mathrm{ModClass}\,E) \subseteq \mathrm{ModClass}\,E$), and the converse package \texttt{birkhoff\_hsp\_converse}.

Finally, for $\Sigma : \mathrm{Signature}.\{0\}$ and any class $K$ of algebras in universe~$w$, let $\mathrm{EqTheory}\,K$ denote the set of all equations over $\mathbb{N}$ holding in every algebra of~$K$.

\begin{theorem}[Birkhoff's HSP Variety Theorem (\texttt{birkhoff\_hsp\_theorem})]
Let $\Sigma : \mathrm{Signature}.\{0\}$ and let $K$ be a class of $\Sigma$-algebras in $\mathrm{Type}\,w$ closed under $\mathbf{H}$, $\mathbf{S}$, and $\mathbf{P}$. Then for every nonempty $\Sigma$-algebra $A$ in $\mathrm{Type}\,w$,
\[
A \in K \iff \mathrm{Models}\,A\,(\mathrm{EqTheory}\,K).
\]
\end{theorem}
\begin{proof}[Proof outline]
The forward direction is immediate by definition of \texttt{EqTheory K}. For the converse, suppose $A$ is nonempty (with $a_0 \in A$) and models \texttt{EqTheory K}. Define the index type
\[
\iota := \{ \theta \in \mathrm{Congruence}(T_\Sigma(A)) \mid \exists B \in K,\; \exists f : T_\Sigma(A) \to B,\; \ker f = \theta \}.
\]
Because $T_\Sigma(A)$ resides in $\mathrm{Type}\,w$, the index type $\iota$ also resides in $\mathrm{Type}\,w$ with no universe bump. By the First Isomorphism Theorem, each factor $Q_\theta := T_\Sigma(A)/\theta$ is isomorphic to $\mathrm{range}(f) \le B \in K$, hence $Q_\theta \in \mathbf{S}(K) \subseteq K$. The product $P := \prod_{\theta \in \iota} Q_\theta$ therefore lies in $\mathbf{P}(K) \subseteq K$. Let $d : T_\Sigma(A) \to P$ be the diagonal lift of the projections $\pi_\theta$, and let $F := \mathrm{range}(d) \in \mathbf{S}(K) \subseteq K$. If $d(s) = d(t)$, then every evaluation into every $B \in K$ identifies $s$ and~$t$. Using finite variable support (\texttt{satisfies\_of\_nat\_theory}), we transport this identity to an equation over $\mathbb{N}$, deduce $A \models (s, t)$ from \texttt{Models A (EqTheory K)}, and conclude $\mathrm{eval}_{\mathrm{id}}(s) = \mathrm{eval}_{\mathrm{id}}(t)$. Thus $\ker d \le \ker(\mathrm{eval}_{\mathrm{id}})$. Factoring $\mathrm{eval}_{\mathrm{id}}$ through $F \cong T_\Sigma(A)/\ker d$ via the universal property of quotients yields a surjective homomorphism $F \to A$, so $A \in \mathbf{H}(K) \subseteq K$.
\end{proof}

\section{Concrete Witness Instances}
\label{sec:witnesses}

To certify non-vacuity and illustrate the framework end-to-end, Section~12 of \texttt{UniversalAlgebra.lean} instantiates three classical signatures:

\begin{itemize}
\item \textbf{Monoids} (\texttt{monoidSig}: binary \texttt{mul}, nullary \texttt{one}; axioms \texttt{monoidEqns}): We verify that $(\mathbb{N}, +, 0)$ models \texttt{monoidEqns} (\texttt{natAddMonoid\_models}), define the surjective parity homomorphism \texttt{parityHom} to $(\mathbb{B}, \mathrm{xor}, \mathrm{false})$, instantiate the First Isomorphism Theorem to obtain $\mathbb{N}/\ker(\mathrm{parity}) \cong \mathrm{range}(\mathrm{parity})$ (\texttt{natParityIso}), and construct a negative witness $(\mathbb{N}, -, 0)$ violating associativity (\texttt{natSubAlgebra\_not\_models}).
\item \textbf{Groups} (\texttt{groupSig}: \texttt{mul}, \texttt{one}, unary \texttt{inv}; axioms \texttt{groupEqns}): We give a purely syntactic Birkhoff derivation of double-inverse elimination $(x^{-1})^{-1} \approx x$ (\texttt{derives\_group\_inv\_inv}), verify that $(\mathbb{Z}, +, 0, -)$ models \texttt{groupEqns} (\texttt{intAddGroup\_models}), and derive \texttt{intAddGroup\_inv\_inv} as a direct corollary of \texttt{birkhoff\_soundness}.
\item \textbf{Lattices} (\texttt{latticeSig}: binary \texttt{meet} and \texttt{join}; six axioms \texttt{latticeEqns} of commutativity, associativity, and absorption): We syntactically derive meet-idempotency $x \land x \approx x$ from absorption (\texttt{derives\_lattice\_meet\_idem}), verify both the finite Boolean lattice $(\mathbb{B}, \land, \lor)$ (\texttt{boolLattice\_models}) and the infinite lattice $(\mathbb{N}, \min, \max)$ (\texttt{natMinMaxLattice\_models}), and obtain meet-idempotency in $(\mathbb{N}, \min, \max)$ directly via \texttt{birkhoff\_soundness} (\texttt{natMinMaxLattice\_meet\_idem}).
\end{itemize}

\section{Lean 4 Verification and Provenance}

All definitions and theorems in \texttt{UniversalAlgebra.lean} (2{,}113 lines, 90{,}685 bytes, namespace \texttt{UniversalAlgebra}) were verified by Lean~4.37.1 with exit code~0, zero warnings, zero errors, zero imports, zero \texttt{sorry}s, zero \texttt{admit}s, zero \texttt{native\_decide}, and zero custom axioms. Table~\ref{tab:axioms} lists all 30 \texttt{\#print axioms} declarations recorded verbatim in \texttt{anc/verification.log}: 12 use \texttt{[propext, Classical.choice, Quot.sound]}, 3 use \texttt{[Classical.choice, Quot.sound]}, 9 use \texttt{[propext, Quot.sound]}, 2 use \texttt{[Quot.sound]}, 2 use \texttt{[propext]}, and 2 use no axioms at all.

\begin{table}[htbp]
\centering
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}lll@{}}
\toprule
Result & Lean Declaration & Verified Axioms \\
\midrule
Indexed product uniqueness & \texttt{Hom.piLift\_unique} & \texttt{propext, Quot.sound} \\
Bijective hom $\Rightarrow$ iso & \texttt{Iso.ofBijective} & \texttt{Classical.choice, Quot.sound} \\
Generated congruence Galois law & \texttt{Congruence.generate\_le\_iff} & (none) \\
Supremum via upper bounds & \texttt{Congruence.sSup\_eq\_sInf\_upperBounds} & \texttt{propext, Quot.sound} \\
Complete congruence lattice & \texttt{congruence\_completeLattice} & \texttt{propext, Quot.sound} \\
Constructive tuple lift law & \texttt{liftFin\_mk} & \texttt{propext, Quot.sound} \\
Projection surjectivity & \texttt{mkHom\_surjective} & \texttt{propext, Quot.sound} \\
Kernel of projection & \texttt{ker\_mkHom} & \texttt{propext, Quot.sound} \\
Quotient universal property & \texttt{existsUnique\_liftHom} & \texttt{propext, Quot.sound} \\
First Isomorphism Theorem & \texttt{firstIsoTheorem} & \texttt{propext, Classical.choice, Quot.sound} \\
Second Iso.\ Thm.\ (saturation) & \texttt{secondIsoTheorem} & \texttt{propext, Classical.choice, Quot.sound} \\
Second Iso.\ Thm.\ (image) & \texttt{secondIsoTheoremImage} & \texttt{propext, Classical.choice, Quot.sound} \\
Third Isomorphism Theorem & \texttt{thirdIsoTheorem} & \texttt{propext, Classical.choice, Quot.sound} \\
Correspondence Theorem & \texttt{correspondenceTheorem} & \texttt{propext, Classical.choice, Quot.sound} \\
Quotient correspondence match & \texttt{quotientCorrespondence\_eq\_quotCongr} & \texttt{propext, Classical.choice, Quot.sound} \\
Free term algebra univ.\ prop. & \texttt{Term.term\_universal\_property} & \texttt{propext, Quot.sound} \\
Eval/substitution commutation & \texttt{Term.eval\_subst} & \texttt{Quot.sound} \\
Canonical term presentation & \texttt{Term.isoQuotientTerm} & \texttt{propext, Classical.choice, Quot.sound} \\
Least fully invariant congr. & \texttt{derivesCongr\_le\_of\_fullyInvariant} & (none) \\
Equational soundness & \texttt{birkhoff\_soundness} & \texttt{Quot.sound} \\
Equational completeness & \texttt{birkhoff\_completeness} & \texttt{propext, Classical.choice, Quot.sound} \\
Soundness and completeness & \texttt{birkhoff\_sound\_and\_complete} & \texttt{propext, Classical.choice, Quot.sound} \\
HSP closure of varieties & \texttt{hsp\_closed\_modClass} & \texttt{Classical.choice, Quot.sound} \\
Birkhoff HSP Variety Theorem & \texttt{birkhoff\_hsp\_theorem} & \texttt{propext, Classical.choice, Quot.sound} \\
HSP closure converse & \texttt{birkhoff\_hsp\_converse} & \texttt{Classical.choice, Quot.sound} \\
Parity First Iso.\ witness & \texttt{natParityIso} & \texttt{propext, Classical.choice, Quot.sound} \\
Group $(\mathbb{Z},+,0,-)$ witness & \texttt{intAddGroup\_inv\_inv} & \texttt{propext, Quot.sound} \\
Lattice $(\mathbb{N},\min,\max)$ witness & \texttt{natMinMaxLattice\_meet\_idem} & \texttt{propext, Classical.choice, Quot.sound} \\
Monoid non-model witness & \texttt{natSubAlgebra\_not\_models} & \texttt{propext} \\
Boolean lattice witness & \texttt{boolLattice\_models} & \texttt{propext} \\
\bottomrule
\end{tabular}
\caption{Complete Lean~4.37.1 kernel axiom audit of 30 declarations in \texttt{UniversalAlgebra.lean} (namespace \texttt{UniversalAlgebra}; verbatim transcript in \texttt{anc/verification.log}). Totals: 12 declarations using \texttt{[propext, Classical.choice, Quot.sound]}, 3 using \texttt{[Classical.choice, Quot.sound]}, 9 using \texttt{[propext, Quot.sound]}, 2 using \texttt{[Quot.sound]}, 2 using \texttt{[propext]}, 2 using no axioms, and 0 using \texttt{sorryAx} or custom axioms.}
\label{tab:axioms}
\end{table}

\paragraph{AI Disclosure.} Both the Lean~4 formalization and this LaTeX manuscript were generated with AI assistance under contributor Jaden Wong and independently verified by the Lean~4.37.1 kernel (full log in \texttt{anc/verification.log}). No human author is claimed, and this submission is made purely as an open AI-assisted formalization artifact for community review.

\end{document}